\documentclass[11pt,a4paper]{article}
\usepackage[utf8]{inputenc}\usepackage[T1]{fontenc}\usepackage{lmodern}
\usepackage[margin=2.3cm]{geometry}\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}\newtheorem{lemma}{Lemma}\newtheorem{hyp}{Hypothesis}

\theoremstyle{remark}
\newcommand{\DHL}{\mathrm{DHL}}
\title{A conditional bound $H_2\le 19\,284$\\ from the sharp minorant of the $182$ argument}
\author{David Niedbala Giraudin\\ \small Independent researcher, France\\ \small ORCID 0009-0009-1526-1178}
\date{23 November 2026}
\begin{document}\maketitle
\begin{abstract}
Let $H_2=\liminf_{n\to\infty}(p_{n+2}-p_n)$. Assuming a distribution statement for the sharp prime
minorant constructed in the recent argument for $H_1\le182$ \cite{A,B,C}, in the form in which that
argument uses it, we prove $\DHL[2240,3]$ and hence $H_2\le 19\,284$. The best bound announced so far
is $19\,844$ \cite{K}. The proof combines Kapila's support-restricted sieve criterion \cite{K} with the
minorant and a certificate in ball arithmetic; the programs and data are in the ancillary files.
The result is conditional on Hypothesis~\ref{hypH} below and has not been checked by a third party.
\end{abstract}

\section{Statement}
Following Polymath \cite{P}, $\DHL[k,j]$ asserts that every admissible $k$-tuple has infinitely many
translates containing at least $j$ primes. If $\DHL[k,3]$ holds and $h_1<\dots<h_k$ is admissible,
then $H_2\le h_k-h_1$.

\begin{theorem}\label{thm}
Assume Hypothesis~\ref{hypH}. Then $\DHL[2240,3]$ and $\DHL[2241,3]$ hold. Consequently $H_2\le 19\,284$.
\end{theorem}

The admissible tuples used have $2240$ and $2241$ elements and diameters $19\,284$ and $19\,290$.
Kapila \cite{K} proved $\DHL[2305,3]$ and $H_2\le19\,844$ from the distribution theorem of \cite{O} on
triply densely divisible moduli; a public discussion of \cite{K} reports $19\,842$ from the same
certificate. The gain here comes from the larger level and the small mass deficit of the minorant of
\cite{A}; the sieve criterion and the trial-function family are those of \cite{K}.

\section{The hypothesis}
Put $a=41361/100000$ and $\lambda=1-2a=0.17278$. For $x\le n<2x$ let $\mathcal S_5(a;x)$ be the set of
products of five distinct primes all of whose pair products are below $x^a$, and let
\[
\varrho_x(n)=\mathbf 1_{\mathbb P}(n)-24\cdot\mathbf 1_{\mathcal S_5(a;x)}(n)
\]
be the sharp minorant of \cite[\S4]{A}. Write $\Delta(f;b,q)=\sum_{n\equiv b\,(q)}f(n)-\frac1{\varphi(q)}
\sum_{(n,q)=1}f(n)$, and let $\mathcal D^{(3)}(Y)$ be the strong triply densely divisible integers
\cite[Def.~3.1]{A}, \cite[Def.~2.1]{O}. Let
\[
\omega=0.014186,\qquad \delta=3.5\cdot10^{-5},\qquad \bar\kappa=\frac{46653544162031}{5\cdot10^{17}}.
\]
\begin{hyp}\label{hypH}
\begin{enumerate}\itemsep2pt
\item[(H1)] $\varrho_x\le\mathbf 1_{\mathbb P}$, $|\varrho_x|\le24$, and $\varrho_x(n)\ne0$ implies that every
prime factor of $n\in[x,2x)$ exceeds $x^{\lambda}$.
\item[(H2)] $\sum_{x\le n<2x}\varrho_x(n)=(1-\kappa+o(1))\,x/\log x$ with $0\le\kappa\le\bar\kappa$.
\item[(H3)] For every fixed $A,\varepsilon>0$, every finite set of primes $I$ with product $P_I$, every
primitive class $b\bmod P_I$ and every interval $J\subseteq[x,2x)$,
\[\sum_{\substack{q\le x^{1/2+2\omega-\varepsilon},\ q\mid P_I\\ q\in\mathcal D^{(3)}(x^{\delta})}}
|\Delta(\varrho_x\mathbf 1_J;b,q)|\ll x(\log x)^{-A}.\]
\item[(H4)] $\sum_{q\le x^{1/2-\varepsilon}}\max_{(b,q)=1}|\Delta(\varrho_x\mathbf 1_J;b,q)|\ll x(\log x)^{-A}$.
\end{enumerate}
\end{hyp}
(H1) and (H2) are proved in \cite[\S\S4.1--4.4]{A}; the value $\kappa=0.0000933070883240\ldots$ was
recomputed independently (Section~\ref{sec:checks}). (H4) is a Bombieri--Vinogradov statement for the
primes and for a convolution of five prime variables. (H3) is the distribution property that \cite{A}
uses for this minorant on its order-three rows \cite[\S\S3.3--3.6]{A}, deduced there from the Type II
estimate \cite[Thm.~2.1, Cor.~9.3]{B}, the Harman construction \cite[Thm.~11.1, Prop.~10.1]{B} and the
Type III estimate \cite[Thm.~1.1]{C}. At the present $(\omega,\delta)$, with the cutoffs
$a$, $I_0=0.34941$, $c=0.41364$, $\tau=10^{-10}$ and handoff $h=9/20$ of \cite{A,B}, all inequalities
required in \cite[\S3.3, \S3.6]{A} and \cite[(2.3), (10.2)--(10.5)]{B} hold, the smallest margin being
$3\cdot10^{-5}$ (file \texttt{run\_final.py}). The order-three rows of \cite{A} use pairs $(\omega,\delta)$
on the same boundary, up to $\omega=71/5000$. We do not prove (H3); the papers \cite{A,B,C} have not been
peer reviewed, and Theorem~\ref{thm} is conditional on them.

\section{The criterion}
Put $\rho=\tfrac14+\omega$. For $u_0,\kappa_0>0$ let $\mathcal R_k(u_0,\kappa_0)$ be the set of
$t\in[0,\infty)^k$ with $\tfrac32v+\sum_{t_i\ge v}t_i\le\kappa_0$ for all $v$ with $u_0<v\le\max_it_i$
\cite[(2.4)]{K}. For $F$ supported in the simplex $\{\sum t_i\le1\}$ put
$Q(F)=\sum_iJ_i(F)/I(F)$, with $I(F)=\int F^2$ and $J_i(F)=\int(\int F\,dt_i)^2\prod_{j\ne i}dt_j$.

\begin{lemma}\label{crit}
Assume Hypothesis~\ref{hypH}. Let $u_0<\delta/\rho$, $\kappa_0<(\frac14+\frac\delta2)/\rho$, $T>0$ with
$\rho T<\lambda$ and $T<\frac25\kappa_0$. Let $F\ne0$ be square integrable, supported in
$\{\sum t_i\le1\}\cap\mathcal R_k(u_0,\kappa_0)\cap[0,T]^k$. If $\rho(1-\bar\kappa)\,Q(F)>m$, then
$\DHL[k,m+1]$ holds.
\end{lemma}
\begin{proof}[Proof sketch]
This is \cite[Thm.~3.1]{K} with enlargement parameter $0$, the prime indicator $\mathbf 1_{\mathbb P}(n+h_i)$
being replaced by $\varrho_x(n+h_i)$, as in the minorant method of Baker and Irving \cite{BI} and
\cite[(6.3)]{A}. Take the Maynard--Tao weights $w_n=A_f(n)^2\ge0$ with $f$ a smooth approximation of
$F(\cdot/\lambda')$, $\lambda'<\rho$. Since the coordinate divisors have prime factors at most
$x^{\rho T}<x^{\lambda}$, (H1) forces $d_i=e_i=1$ on the support of $\varrho_x(n+h_i)$ \cite[\S4.1]{A}.
The remaining moduli $q=W[D,E]$ are either below $x^{1/2-c'}$, where (H4) applies, or lie below
$x^{1/2+2\omega-c'}$ and in $\mathcal D^{(3)}(x^\delta)$ by \cite[Lemma~2.5]{K}, which uses only the
support of $F$; there (H3) applies. Hence $\sum_nw_n\varrho_x(n+h_i)$ equals $(1-\kappa+o(1))$ times the
main term obtained for primes, with $\kappa\le\bar\kappa$ by (H2); the coprimality of the mean to $q$
follows from the roughness in (H1). Because the enlargement parameter is $0$, the sum is evaluated
directly and no positivity of $\varrho_x$ is used (this is the only point where the argument of
\cite[Thm.~3.1]{K}, which uses $\mathbf 1_{\mathbb P}\ge0$ for its enlarged support, is modified).
Summing over $i$ and using $\sum_i\mathbf 1_{\mathbb P}(n+h_i)\ge\sum_i\varrho_x(n+h_i)$ with $w_n\ge0$ gives
a translate with at least $m+1$ primes once $\rho(1-\bar\kappa)Q(F)>m$, after letting $\lambda'\to\rho$.
\end{proof}

\section{Trial functions and certificates}
As in \cite[\S4]{K}, $F_0(t)=\psi(t_1+\dots+t_k)\prod_ig(t_i)$ with
$g(t)=\mathbf 1_{[0,T]}(t)/(c+(k-1)t)$, and $\psi\ge0$ a step function on $256$ equal cells of $[0,1]$
with values in $2^{-30}\mathbb Z$. We use $F=F_0\mathbf 1_{\mathcal R_k(u_0,\kappa_0)}$ with
\[
u_0=0.999\,\delta/\rho,\qquad \kappa_0=(1-10^{-6})(\tfrac14+\tfrac\delta2)/\rho .
\]
The exact rationals $c$, $T$ and $\psi$ are in \texttt{cert\_k2240.json} and \texttt{cert\_k2241.json};
one checks $T<\frac25\kappa_0$ and $\rho T<0.1<\lambda$.

\paragraph{Quotient.} $Q(F_0)=\frac{k}{m_2}\,\mathbb E[\Psi(S_{k-1})^2]/\mathbb E[\psi(S_k)^2]$, where
$m_2=\int g^2$, $S_n$ is a sum of $n$ independent variables of density $g^2/m_2$ and
$\Psi(s)=\int\psi(s+t)g(t)\,dt$. The program \texttt{certq.py} bounds it from below in ball arithmetic
(Arb, through python-flint): the law of $S_n$ is expanded in a Fourier series of period $8$, using the
characteristic function of $g^2/m_2$ in closed form (cosine and sine integrals); the truncation of the
series, the periodisation and the variation of $\Psi^2$ on each of about $10^4$ (resp.\ $3\cdot10^4$)
subintervals are bounded explicitly.

\paragraph{Support restriction.} Since $\psi\ge0$, for each $i$,
$J_i(F_0)-J_i(F)\le2C^2m_1^2m_2^{k-1}\,\mathbb P^*(\text{violation},\ S\le1)$, with $C=\max\psi$,
$m_1=\int g$ and $\mathbb P^*$ the law in which one coordinate has density $g/m_1$ and the others
$g^2/m_2$. A violation is witnessed at an actual coordinate. The program \texttt{losscert.py} covers the
witness by 800 geometric bins and bounds each bin by the joint heavy-count/light-sum inequality of
\cite[(5.4)]{K} with interval-arithmetic integrals and binomial tails.

\begin{center}\begin{tabular}{lcccc}\toprule
$k$ & $Q(F_0)\ge$ & loss $\le$ & $2/(\rho(1-\bar\kappa))$ & margin $\ge$\\\midrule
$2240$ & $7.571154116$ & $1.99\cdot10^{-6}$ & $7.571130308$ & $2.18\cdot10^{-5}$\\
$2241$ & $7.571511885$ & $1.75\cdot10^{-6}$ & $7.571130308$ & $3.79\cdot10^{-4}$\\\bottomrule
\end{tabular}\end{center}
With $m=2$ Lemma~\ref{crit} gives $\DHL[2240,3]$ and $\DHL[2241,3]$.

\paragraph{Tuples.} \texttt{tuple\_2240.txt} and \texttt{tuple\_2241.txt} are windows of the admissible set
defined by the residue system of \cite{K} for $H_2$; their diameters are $19\,284$ and $19\,290$. The
program \texttt{verify\_tuple.py} checks, by two independent methods, that for every prime
$p\le k$ some class modulo $p$ is missed.

\section{Consistency checks}\label{sec:checks}
\begin{itemize}\itemsep1pt
\item For the parameters of \cite[\S4]{K} at $k=2355$ ($\beta=2.94$), \texttt{certq.py} gives
$Q\ge7.62016$; the first version of \cite{K} (hexagon:2610.00419v1) reports $7.62015$ for its own trial
of this family at $k=2355$.
\item A separate floating-point computation of the same quotient on grids of $2^{21}$ to $2^{24}$ points
converges to $7.62025$ at $k=2355$, above the certified bound.
\item The mass deficit $\kappa$ of \cite[(4.2)]{A}, integrated independently on the three simplices of
\cite[\S4.5]{A}, is $9.330708832406\cdot10^{-5}$. This agrees with the enclosure
$0.000093307088324061<\kappa<0.000093307088324062$ of \cite{A}. The three simplex volumes are
$125/5184$, $625/20736$ and $625/6912$.
\item \texttt{verify\_cert.py} recomputes both certificates from the stored rational data.
\end{itemize}

\section*{Statement on verification and on the use of AI}
The mathematics, the computations and the writing were produced with Claude (Anthropic) under the
author's direction. Nothing in this note has been checked by a third party. The result is
computer-assisted and conditional: it rests on Hypothesis~\ref{hypH}, taken from \cite{A,B,C}, and on
the programs in the ancillary files, which anyone can rerun. To the author's knowledge, as of
23 November 2026 no bound for $H_2$ below $19\,842$ had been announced.

\end{document}